\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[a4paper,textwidth=155mm,textheight=239mm,centering]{geometry}
\usepackage{amssymb,indentfirst,microtype,xcolor}
\usepackage[colorlinks,linkcolor=blue,citecolor=red,urlcolor=blue,linktoc=all,pdfauthor={},pdftitle={Disproof of universal existence for orthogonal decompositions into Cartan subalgebras}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\spp}{\mathfrak{sp}}
\newcommand{\T}{\mathcal T}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\av}{av}
\title{Disproof of universal existence for orthogonal\\decompositions into Cartan subalgebras}
\date{January 2, 2027}
\begin{document}
\begin{abstract}
We prove that $\spp_6(\C)$ has no orthogonal decomposition into Cartan subalgebras. This answers Kostrikin's Problem~2.54 in the \emph{Dniester Notebook} (1993) in the negative.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Let $\g$ be a finite-dimensional complex simple Lie algebra. Its Killing form is
$B(X,Y)=\tr(\ad X\,\ad Y)$, where $\ad X$ sends $Y$ to $[X,Y]$.
An \emph{orthogonal decomposition} of $\g$ is a vector space direct sum
\[
 \g=\h_1\oplus\cdots\oplus\h_m
 \qquad\text{with}\qquad B(\h_a,\h_b)=0\quad(a\ne b)
\]
in which each $\h_a$ is a Cartan subalgebra.

Thompson used a decomposition of the Lie algebra of type $E_8$ into $31$ mutually orthogonal Cartan subalgebras in his construction of the sporadic simple group $\mathrm{Th}$. A subgroup of the stabilizer of this decomposition preserves a lattice in the Lie algebra. This connection with finite groups and lattices led to the study of such decompositions in other types. See Kantor~\cite{Ka} and Kostrikin and Tiep~\cite{KT}.

In 1981 A.~I.~Kostrikin, I.~A.~Kostrikin and Ufnarovskii~\cite[Section~1, Theorem~1 and Hypothesis~1]{KKU} gave constructions for several families and conjectured nonexistence for others, including $C_3$. In type $A_{n-1}$ the known prime power construction uses $n+1$ Cartan subalgebras of dimension $n-1$. In type $C_n$ the corresponding construction for $n$ a power of two uses $2n+1$ Cartan subalgebras of dimension $n$. The numbers of summands follow by dividing $n^2-1$ and $n(2n+1)$ by the respective ranks. Orthogonal decompositions are also known in all other types. Kostrikin and Tiep \cite[Conjecture~0.1]{KT} record the conjecture that the two arithmetic conditions are necessary.

In the \emph{Dniester Notebook} \cite[Problem~2.54, p.~36]{Dn}, A.~I.~Kostrikin asked the following question, expressed here in the terminology above.
\begin{quote}\itshape
Does every finite-dimensional complex simple Lie algebra admit an orthogonal decomposition into Cartan subalgebras?
\end{quote}
Kostrikin proposed $A_5$ as a possible counterexample. The first cases in the two series for which the conjecture predicts nonexistence are $A_5$ and $C_3$. Kantor~\cite{Ka} listed both as open in 1996. We settle the latter case.
\begin{theorem}\label{main}
The complex simple Lie algebra $\spp_6(\C)$ of type $C_3$ admits no orthogonal decomposition into Cartan subalgebras.
\end{theorem}

Tiep's classification \cite[Main Theorem]{Ti} excludes an irreducible decomposition, one whose stabilizer in the automorphism group acts irreducibly on the Lie algebra. Torstensson~\cite{To} excluded a monomial decomposition. In this case one summand is the diagonal Cartan subalgebra and each summand has a basis of invertible monomial matrices in the same coordinates.

Two orthonormal bases are called mutually unbiased if all squared absolute values of inner products between their vectors are equal. In dimension $n$ this value is $1/n$. For $\mathfrak{sl}_n(\C)$, Boykin, Sitharam, Tiep and Wocjan \cite[Theorems~5.1 and~5.2]{BSTW} related families of such bases to pairwise orthogonal Cartan subalgebras each closed under the Hermitian adjoint. For the compact real form $\spp(3)$ the corresponding bases lie in the quaternionic space $\mathbb H^3$. MacGregor \cite[Corollary~8.9]{M1} excluded a decomposition of $\spp(3)$ and, equivalently, a decomposition of $\spp_6(\C)$ whose summands are permuted by a compact conjugation. Here a compact conjugation is a conjugate-linear involutive Lie automorphism with compact fixed real form. MacGregor also proved that the maximum number of mutually unbiased bases in quaternionic dimension three is four~\cite{M2}.

For the complex algebra, a decomposition would give seven decompositions of $\C^6$ into symplectic planes. We fix one of them. The other six give three Gram matrices $G_0,G_1,G_2$ of order six whose pairwise products vanish. We adapt the signed area calculation of \cite[Lemma~1]{M2} to the algebra $\C\times\C$ with the two factors interchanged. For each $b$, column $b$ of $G_1-G_0$ and column $b$ of $G_2-G_0$ are linearly dependent. These conditions force three disjoint sets of at least three indices among the six column indices.

\section{Cartan subalgebras and symplectic planes}\label{planes}
Let $V=\C^6$ with alternating form $\langle u,v\rangle=u^tJv$, where
\[
 J=\diag(J_2,J_2,J_2),\qquad
 J_2=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Write $I$ for the identity of the indicated size, $X^\sharp=J^{-1}X^tJ$ and
\[
 \g=\spp_6(\C)=\{X\in\operatorname{End}(V): X^\sharp=-X\},
 \qquad [X,Y]=XY-YX.
\]
We use the definition of a Cartan subalgebra as a nilpotent self-normalizing subalgebra. Thus the sequence $\h,[\h,\h],[\h,[\h,\h]],\ldots$ reaches zero and $[X,\h]\subseteq\h$ for $X\in\g$ implies $X\in\h$.

\begin{lemma}\label{simple}
The Lie algebra $\g$ is simple of dimension $21$, and $B(X,Y)=8\tr(XY)$ on $\g$.
\end{lemma}
\begin{proof}
The map $X\mapsto JX$ identifies $\g$ with the symmetric matrices, giving the dimension. For $u,v\in V$ put
\[
 (u\circ v)x=\langle u,x\rangle v+\langle v,x\rangle u,\qquad S_u=u\circ u.
\]
Since $\langle u,x\rangle=-(Ju)^tx$, the matrices $JS_u=-2(Ju)(Ju)^t$ span the symmetric matrices by polarization. Thus the $S_u$ span $\g$.

Let a nonzero ideal contain $X\ne0$. Since $JX$ is symmetric and nonzero, some $u$ satisfies $\langle u,Xu\rangle\ne0$. As $S_u^2=0$,
\[
 [S_u,[S_u,X]]=-2S_uXS_u=-4\langle u,Xu\rangle S_u.
\]
Hence the ideal contains $S_u$. Applying the same formula with $S_v$ and $S_u$ in place of $S_u$ and $X$ gives $8\langle u,v\rangle^2 S_v$. If $\langle u,v\rangle=0$, choose $w$ with $\langle u,w\rangle\ne0$ and use
$2S_v=S_{v+w}+S_{v-w}-2S_w$. Thus the ideal is $\g$, and the displayed brackets also show that $\g$ is nonabelian.

The symmetric square of $V$ maps isomorphically onto $\g$ by sending the symmetric product of $u,v$ to $u\circ v$, by spanning and dimension. The identity
$[X,u\circ v]=Xu\circ v+u\circ Xv$ follows from $\langle u,Xx\rangle=-\langle Xu,x\rangle$. Hence $\ad X$ corresponds to the restriction of $X\otimes I+I\otimes X$ to the symmetric tensors. For the interchange $\tau(u\otimes v)=v\otimes u$, the projection onto them is $(I+\tau)/2$. In a tensor product basis,
$\tr(\tau(C\otimes D))=\sum_{i,j} C_{ji}D_{ij}=\tr(CD)$.
The product of the two operators for $X,Y$ is
\[
 XY\otimes I+X\otimes Y+Y\otimes X+I\otimes XY.
\]
Its trace is $12\tr(XY)$ since $\tr X=\tr X^\sharp=-\tr X$ and similarly for $Y$. After multiplication by $\tau$ the trace is $4\tr(XY)$. Taking the average gives the assertion.
\end{proof}

Throughout, $\tr$ denotes the ordinary trace on the space in question. The form $(X,Y)=\tr(XY)/2$ on $\operatorname{End}(V)$ is nondegenerate, as one sees on matrix units. Since $\sharp$ is an involution preserving this form, its two eigenspaces are orthogonal and nondegenerate. The $+1$ eigenspace is the orthogonal sum of $\C I$ and
\[
 W=\{X:X^\sharp=X,\ \tr X=0\},\qquad \dim W=36-21-1=14.
\]

\begin{lemma}\label{cartan}
For each summand $\h$ of an orthogonal decomposition of $\g$ there is a symplectic basis in which
\[
 \h=\{\diag(t_0Z,t_1Z,t_2Z): t_i\in\C\},\qquad Z=\diag(1,-1).
\]
\end{lemma}
\begin{proof}
The restriction of $(\, ,\, )$ to $\h$ is nondegenerate since the form on $\g$ is nondegenerate and the other summands are orthogonal to $\h$ by Lemma~\ref{simple}.

Fix $T\in\h$. For $U\in\h$, $(\ad T)^r U=0$ for all sufficiently large $r$ by nilpotence. The identity
\[
 (T-\lambda I)^m U=\sum_{r=0}^m\binom mr ((\ad T)^rU)(T-\lambda I)^{m-r}
\]
follows by induction. Applying it to a generalized $\lambda$-eigenvector for large $m$ shows that $U$ preserves each generalized eigenspace of $T$. Let $T_s$ act by $\lambda$ on that space. Two such spaces for $\lambda,\mu$ are orthogonal for the alternating form if $\lambda+\mu\ne0$. Indeed,
$\langle(T-\lambda I)^m u,v\rangle=(-1)^m\langle u,(T+\lambda I)^m v\rangle$,
and $T+\lambda I$ is invertible on the second space. Thus $T_s^\sharp=-T_s$. It commutes with $\h$, so self-normalization gives $T_s\in\h$.

All the $T_s$ commute and are diagonalizable. Let $L$ be any simultaneous eigenspace of this family, including the common kernel if nonzero. Each element of $\h$ preserves $L$ since it commutes with all $T_s$. On $L$ every $T\in\h$ acts as a scalar plus a nilpotent operator. The scalar equals $\tr(T|_L)/\dim L$. Consequently $(T-T_s)|_L$ depends linearly on $T$. Its square has trace zero. Applying this to $T+U$ and subtracting the two individual square traces gives, by cyclicity,
$\tr(((T-T_s)(U-U_s))|_L)=0$. Also $\tr(((T-T_s)U_s)|_L)=0$ since $U_s$ acts by a scalar. Summing over $L$ gives $(T-T_s,U)=0$ for all $U\in\h$. Hence $T=T_s$.

For the resulting simultaneous eigenspaces of $\h$, the weights are the linear functions giving the eigenvalues. Only opposite weights can pair under the alternating form. Nondegeneracy gives dual bases on each pair of opposite nonzero weight spaces and a symplectic basis on the zero weight space. A basis with form matrix $J$ is called symplectic. Ordering these vectors in symplectic pairs puts $\h$ inside the displayed diagonal algebra. That algebra centralizes $\h$, hence equals it.
\end{proof}

A \emph{frame} is a decomposition of $V$ into three mutually orthogonal nondegenerate planes for the alternating form. Number the planes $0,1,2$. For a frame $a$ let $P_{ai}$ be the projection onto plane $i$ along the other two. Since its image and kernel are orthogonal, $P_{ai}^\sharp=P_{ai}$. Put
\[
 U_a=W\cap\operatorname{span}\{P_{a0},P_{a1},P_{a2}\},\qquad
 E_a X=\frac12\sum_{i=0}^2\tr(P_{ai}X)P_{ai}\quad(X\in W).
\]
The three projectors are orthonormal for $(\, ,\, )$ and sum to $I$. Thus $U_a$ has dimension two and $E_a$ is the orthogonal projection onto it, since its coefficients sum to zero.

\begin{proposition}\label{complete}
An orthogonal decomposition of $\g$ gives seven frames satisfying
\begin{equation}\label{eq:frames}
 \sum_a E_a=I_W,\qquad \tr(P_{ai}P_{bj})=2/3\quad(a\ne b).
\end{equation}
\end{proposition}
\begin{proof}
By Lemmas~\ref{simple} and~\ref{cartan} there are $21/3=7$ summands. Take their frames from Lemma~\ref{cartan}. Let $H_{ai}$ act by $Z$ on plane $i$ of frame $a$ in its chosen basis and by zero elsewhere. Together they form an orthonormal basis $\mathcal B$ of $\g$ for $(\, ,\, )$. Projecting any $X\in\operatorname{End}(V)$ onto the $-1$ eigenspace of $\sharp$ gives
\[
 \sum_{H\in\mathcal B}H\tr(HX)=X-X^\sharp.
\]
For scalar indices $i,j,k,l\in\{1,\ldots,6\}$, comparing the coefficient of $X_{jl}$ in entry $(i,k)$ gives
\[
 \sum_{H\in\mathcal B}H_{ik}H_{lj}
 =\delta_{ij}\delta_{kl}-(J^{-1})_{il}J_{jk}.
\]
Multiplying by $X_{kl}$ and summing over $k,l$ gives
$\sum_H HXH=\tr(X)I+X^\sharp$, since $J_{jk}=-J_{kj}$.

In any of these bases, the $(j,i)$ block of $X^\sharp$ is the adjugate $\adj(X_{ij})$ of the two by two block $X_{ij}$, by
\[
 J_2^{-1}\begin{pmatrix}a&c\\b&d\end{pmatrix}J_2
 =\begin{pmatrix}d&-b\\-c&a\end{pmatrix}.
\]
For $X\in W$ each diagonal block equals its own adjugate, hence is scalar since $a=d$ and $b=c=0$ in the displayed formula. Hence $H_{ai}XH_{ai}$ retains just this block, equal on its plane to $\tr(P_{ai}X)I/2$. Thus $\sum_i H_{ai}XH_{ai}=E_aX$. The full sum is $X$.

The images of the seven projections span $W$ and their dimensions add to $14$. Their sum is direct. For $X\in U_b$, comparison of $X=E_bX$ with $X=\sum_a E_aX$ gives $E_aX=0$ for $a\ne b$. Taking $X=P_{bj}-I/3$ gives $\tr(P_{ai}P_{bj})=\tr(P_{ai})/3=2/3$.
\end{proof}
\section{Three Gram matrices}\label{gram}
Suppose that seven frames satisfy \eqref{eq:frames}. Fix one frame $a$ and a symplectic basis adapted to it. Label the other frames $b=1,\ldots,6$. Plane indices $i,j,k$ belong to $\mathbb Z/3\mathbb Z$. Fix a primitive cube root $\omega$ of unity and put
\[
 \Omega=\diag(\omega,\omega^{-1}),\qquad
 F_{ij}=3^{-1/2}\Omega^{ij}.
\]
Here $F$ is a matrix of three by three blocks of size two. The identity $\sum_k\Omega^{(i-j)k}=3\delta_{ij}I$ shows that $(F^{-1})_{ij}=3^{-1/2}\Omega^{-ij}$ and $F^{-1}=F^\sharp$. We write $\SL_2(\C)$ for the complex two by two matrices of determinant one.

\begin{lemma}\label{fourier}
For each $b$ a symplectic basis adapted to $b$ can be chosen with column matrix
\[
 S_b=\diag(q_{0b},q_{1b},q_{2b})F,\qquad q_{ib}\in\SL_2(\C).
\]
Every block of $S_b^{-1}S_c$ for $b\ne c$ has determinant $1/3$.
\end{lemma}
\begin{proof}
Fix adapted symplectic bases for two distinct frames. Let the columns of $S$ be the vectors of the second basis expressed in the first. Since $S^tJS=J$, we have $(S^{-1})_{ji}=\adj(S_{ij})$. In the first basis the projector onto plane $j$ of the second frame is $S$ times the $j$th coordinate plane projector times $S^{-1}$. Its $(i,i)$ block is $S_{ij}(S^{-1})_{ji}$. Thus the trace of the product of projectors for planes $i,j$ is
$\tr(S_{ij}\adj(S_{ij}))=2\det S_{ij}$.
This proves the determinant assertion for any two distinct frames.

For the transition from $a$ to $b$ put $M_{ij}=\sqrt3 S_{ij}$. All $M_{ij}$ belong to $\SL_2(\C)$. Set
\[
 L_i=M_{i0}^{-1},\qquad R_j=(L_0 M_{0j})^{-1},\qquad
 S'=\diag(L_i)_{i=0}^2\, S\,\diag(R_j)_{j=0}^2.
\]
The matrix $S'$ is symplectic since $D^tJ_2D=(\det D)J_2$ and all the $L_i,R_j$ have determinant one. Each block of $\sqrt3 S'$ has determinant one and its first block row and column consist of identity matrices. For $i,j\ne0$, the $(i,0)$ block of $S'(S')^\sharp$ and the $(0,j)$ block of $(S')^\sharp S'$ give one third of the corresponding row and column sums of $\sqrt3 S'$. Both sums vanish. Thus $\sqrt3 S'$ is
\[
 \begin{pmatrix} I&I&I\\ I&M&-I-M\\ I&-I-M&M\end{pmatrix}.
\]
Now $1=\det(-I-M)=1+\tr M+\det M$ yields $\tr M=-1$. The characteristic polynomial is $t^2+t+1$, so $-I-M=M^{-1}$ and $M$ is conjugate to $\Omega$. Choose $A$ with $A^{-1}MA=\Omega$, scaling one eigenvector to make $\det A=1$. Conjugating every block by the same change of basis gives $\sqrt3 F$. Thus $LSR=F$ for $L=\diag(A^{-1}L_i)_{i=0}^2$ and $R=\diag(R_jA)_{j=0}^2$. Right multiplication by $R$ changes only the bases within the planes of $b$. Thus $S_b=SR=L^{-1}F$ in the fixed basis of $a$.
\end{proof}

Put
\[
 w_{ib}=q_{ib}Zq_{ib}^{-1},\qquad
 G_i=\left(\tfrac12\tr(w_{ib}w_{ic})\right)_{1\le b,c\le6}.
\]
Each $G_i$ is symmetric with diagonal entries one since $w_{ib}^2=I$.

\begin{lemma}\label{prod}
For $i\ne j$ we have $G_iG_j=0$.
\end{lemma}
\begin{proof}
For an arbitrary two by two matrix $T$ let $X$ have blocks $X_{ij}=T$, $X_{ji}=\adj T$ and all others zero. Then $X\in W$ and $E_aX=0$. By Lemma~\ref{fourier},
\[
 (P_{bk})_{ij}=\tfrac13q_{ib}\Omega^{(i-j)k}q_{jb}^{-1}.
\]
The two contributions to $\tr(P_{bk}X)$ agree since
$\tr(\adj D)=\tr D$ and $\adj(CD)=(\adj D)(\adj C)$ for two by two matrices, by direct multiplication. Thus for $N=q_{ib}^{-1}Tq_{jb}$,
\[
 \tr(P_{bk}X)=2\tr((P_{bk})_{ji}T)=\tfrac23\tr(\Omega^{-(i-j)k}N).
\]
Consequently
\begin{align*}
 (E_bX)_{ij}
 &=\tfrac19 q_{ib}\Big(\sum_k\Omega^{(i-j)k}\tr(\Omega^{-(i-j)k}N)\Big)q_{jb}^{-1}\\
 &=\tfrac13 q_{ib}\diag(N_{11},N_{22})q_{jb}^{-1}
 =\tfrac16(T+w_{ib}Tw_{jb}).
\end{align*}
Indeed the mixed coefficients sum to $\sum_k\omega^{\pm2(i-j)k}=0$ since $i\ne j$, and $2\diag(N_{11},N_{22})=N+ZNZ$.
Summing over the six frames gives $T$ by \eqref{eq:frames}. Hence
$\sum_b w_{ib}Tw_{jb}=0$ for every $T$. Taking $T$ to be the matrix unit in position $(s,t)$ and reading entry $(p,u)$ gives
\[
 \sum_b(w_{ib})_{ps}(w_{jb})_{tu}=0.
\]
Multiply by $(w_{ic})_{sp}(w_{jd})_{ut}/4$ and sum over $p,s,t,u$. This gives $(G_iG_j)_{cd}=0$.
\end{proof}

\section{A signed area identity}\label{area}
For distinct $b,c,d$ we shall prove that the three points
\[
 \big((G_i)_{bc},(G_i)_{bd}\big),\qquad i=0,1,2,
\]
are collinear. We use the trace calculation of MacGregor~\cite[Lemma~1]{M2} with an involution that accommodates arbitrary complex matrices of determinant one.

Let $\T=\C\times\C$ with componentwise operations. Identify $\C$ with the diagonal subalgebra. For $z=(u,v)$ put
$\bar z=(v,u)$, $N(z)=z\bar z=uv$ and $\av(z)=(z+\bar z)/2$.
For matrices over $\T$ take traces and determinants componentwise and put $P^*=\bar P^t$. Encode a complex matrix by
\[
 \iota\begin{pmatrix}a&b\\c&d\end{pmatrix}
 =\begin{pmatrix}\alpha&\beta\\-\bar\beta&\bar\alpha\end{pmatrix},
 \qquad \alpha=(a,d),\quad\beta=(b,-c).
\]
For a two by two complex matrix $D$, the two components of $\iota(D)$ are $D$ and $J_2DJ_2^{-1}$. Hence $\iota$ preserves sums, products, traces and determinants, with
$\det\iota(D)=N(\alpha)+N(\beta)$. Also $\iota(D)^*=\adj(\iota(D))$, which is its inverse for $D\in\SL_2(\C)$. We use $Z=\diag(1,-1)$ with diagonal scalars in $\T$. In particular $\iota(Z)=(Z,-Z)$ in component notation, so
\begin{equation}\label{twoZ}
 \tr(Z\iota(D)Z\iota(D)^*)=\tr(ZDZD^{-1})
 \quad(D\in\SL_2(\C)),
\end{equation}
since $J_2^{-1}ZJ_2=-Z$ and the two signs cancel.

For a triple $P=(P_i)_{i\in\mathbb Z/3\mathbb Z}$ of two by two matrices over $\T$ write
$\mathcal A_i(P)=P_i\odot\overline{P_{i+1}}$, where $\odot$ denotes entrywise multiplication.
\begin{lemma}\label{auto}
If $b\ne c$ and $P_i=\iota(q_{ib}^{-1}q_{ic})$, then
\[
 \sum_i \mathcal A_i(P)=0,\qquad \tfrac12\tr(ZP_i ZP_i^*)=(G_i)_{bc}.
\]
\end{lemma}
\begin{proof}
The trace formula follows from \eqref{twoZ} by cyclic permutation. Write $\alpha_i,\beta_i$ for the first row of $P_i$. Put $\xi=(\omega,\omega^{-1})$ and $\widehat z(s)=\sum_i \xi^{is}z_i$ for $s\in\mathbb Z/3\mathbb Z$ and triples of scalars in $\T$. Since $\iota(\Omega)=\diag(\xi,\xi^{-1})$, and $S_b^{-1}S_c=F^{-1}\diag(q_{ib}^{-1}q_{ic})_{i=0}^2 F$, the encoding of $3(S_b^{-1}S_c)_{jk}$ is
\[
 \sum_i \iota(\Omega)^{-ji}P_i\iota(\Omega)^{ik}.
\]
Its first row is $\widehat\alpha(k-j),\widehat\beta(-k-j)$. Its determinant is $9/3=3$ by Lemma~\ref{fourier}. Hence
\[
 N(\widehat\alpha(k-j))+N(\widehat\beta(-k-j))=3.
\]
The two arguments range independently since the linear map on $(j,k)$ has determinant $2$ modulo three. Each norm is therefore constant. For $z=\alpha,\beta$ we obtain
\[
 0=\tfrac13\sum_s\xi^s N(\widehat z(s))
 =\sum_{i,l}z_i\bar z_l\,\tfrac13\sum_s\xi^{s(1+i-l)}
 =\sum_i z_i\overline{z_{i+1}}.
\]
Here $\bar\xi=\xi^{-1}$ and the sum of powers is evaluated in each component. The two equations and their images under the involution give all four entries.
\end{proof}

\begin{lemma}\label{col}
For distinct $b,c,d$ put $x_i=(G_i)_{bc}$ and $y_i=(G_i)_{bd}$. Then
\[
 \sum_i(x_i y_{i+1}-x_{i+1}y_i)=0.
\]
\end{lemma}
\begin{proof}
Take $P_i=\iota(q_{ib}^{-1}q_{ic})$ and $Q_i=\iota(q_{ib}^{-1}q_{id})$. Write
\[
 A_i=\mathcal A_i(P),\quad B_i=\mathcal A_i(Q),\quad R_i=\mathcal A_i(P^*Q),
 \qquad (P^*Q)_i=P_i^*Q_i=\iota(q_{ic}^{-1}q_{id}).
\]
By Lemma~\ref{auto}, $\sum_i A_i=\sum_i B_i=\sum_i R_i=0$. Set
\[
 \Phi(P,Q)=\sum_i\av\tr(ZR_i ZB_i^*A_{i+1}).
\]
Interchanging $P,Q$ replaces $R_i$ by $R_i^*$, since $*$ respects entrywise products. Taking the adjoint inside $\av\tr$ leaves its value unchanged. By cyclicity,
\[
 \Phi(P,Q)-\Phi(Q,P)
 =\sum_i\av\tr\big(ZR_i Z(B_i^*A_{i+1}-B_{i+1}^*A_i)\big).
\]
The parenthesis is independent of $i$. Indeed
\[
 B_{i+1}^*A_{i+2}-B_{i+2}^*A_{i+1}
 =-B_{i+1}^*(A_i+A_{i+1})+(B_i+B_{i+1})^*A_{i+1}.
\]
Since $\sum_i R_i=0$, we have $\Phi(P,Q)=\Phi(Q,P)$.

Put $H_i=Q_iZQ_i^*$ and $K_i=P_iZP_i^*$. These matrices are self-adjoint for $*$, and
$\tr(ZH_i)=2y_i$, $\tr(ZK_i)=2x_i$ by Lemma~\ref{auto}. For two by two matrices over $\T$,
\[
 2(U\odot V)Z(S\odot T)
 =(UZS)\odot(VT)+(US)\odot(VZT).
\]
In entry $(l,k)$ the coefficient of $U_{lr}V_{ls}S_{rk}T_{sk}$ on the right is $Z_{rr}+Z_{ss}$, zero for $r\ne s$ and $2Z_{rr}$ otherwise. Apply this formula with
\[
 U=P_i^*Q_i,\quad V=\overline{P_{i+1}^*Q_{i+1}},\quad
 S=Q_i^*,\quad T=\overline{Q_{i+1}^*}.
\]
Using $Q_iQ_i^*=I$ gives
\begin{equation}\label{expand}
 2R_i ZB_i^*=(P_i^*H_i)\odot\overline{P_{i+1}^*}
       +P_i^*\odot\overline{P_{i+1}^*H_{i+1}}.
\end{equation}

Fix $l,k\in\{1,2\}$ and write $z_i=(P_i)_{lk}$ and $\eta_i=(H_iP_i)_{lk}$. Entry $(k,l)$ of \eqref{expand} is $\bar\eta_i z_{i+1}+\bar z_i\eta_{i+1}$. In the trace it pairs with $(A_{i+1})_{lk}=z_{i+1}\bar z_{i+2}$. The contribution to $2\Phi(P,Q)$ before multiplication by $Z_{kk}$ is
\begin{align*}
 &\sum_i\av\big((\bar\eta_i z_{i+1}+\bar z_i\eta_{i+1})z_{i+1}\bar z_{i+2}\big)\\
 &\quad=\sum_i\av\big(\bar\eta_i z_{i+1}
        (z_{i+1}\bar z_{i+2}+z_{i+2}\bar z_i)\big)\\
 &\quad=-\sum_i N(z_{i+1})\av(\bar\eta_i z_i).
\end{align*}
For the first equality replace $i$ by $i-1$ in the second term and use
\[
 \av(\bar z_{i-1}\eta_i z_i\bar z_{i+1})
 =\av(\bar\eta_i z_{i+1} z_{i+2}\bar z_i)
\]
by invariance under the involution and $i-1=i+2$ modulo three. For the second use $\sum_i z_i\bar z_{i+1}=0$, so the parenthesis equals $-z_i\bar z_{i+1}$.

Writing the first row of $P_i$ as $\alpha_i,\beta_i$ gives
$N(\alpha_i)+N(\beta_i)=1$ and $x_i=N(\alpha_i)-N(\beta_i)$ by multiplication in $\tr(ZP_iZP_i^*)/2$. The diagonal entries have norm $N(\alpha_i)$ and the others have norm $N(\beta_i)$. Thus $2N(z_{i+1})=1+Z_{ll}Z_{kk}x_{i+1}$, giving
\[
 2Z_{kk}N(z_{i+1})=Z_{kk}+Z_{ll}x_{i+1}.
\]
Restoring the weight $Z_{kk}$ and summing over $l,k$ now gives
\begin{align*}
 4\Phi(P,Q)
 &=-\sum_i\av\big(\tr(ZP_i^*H_iP_i)
            +x_{i+1}\tr(P_i^*H_iZP_i)\big)\\
 &=-\sum_i\big(\tr(H_iK_i)+2x_{i+1}y_i\big).
\end{align*}
Indeed $\bar\eta_i=(P_i^*H_i)_{kl}$, so weighting by $Z_{kk}$ puts $Z$ at the front of the first trace and weighting by $Z_{ll}$ puts it before $P_i$ in the second. Cyclic permutation gives $\tr(H_iK_i)$ and $\tr(H_iZ)$, both fixed by the involution since the factors are self-adjoint. Interchanging $P,Q$ preserves the first trace and interchanges $x,y$. Subtraction gives
\[
 0=4(\Phi(P,Q)-\Phi(Q,P))=2\sum_i(x_i y_{i+1}-x_{i+1}y_i).\qedhere
\]
\end{proof}

\clearpage
\section{Directions of the column differences}\label{endproof}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose that $\g$ has an orthogonal decomposition. Apply Proposition~\ref{complete} and construct $G_0,G_1,G_2$ as in Section~\ref{gram}. Put
\[
 D=G_1-G_0,\qquad E=G_2-G_0.
\]
Both matrices are symmetric with zero diagonal. For fixed $b$ let $d_b=De_b$ and $f_b=Ee_b$, where $e_b$ is the $b$th coordinate vector of $\C^6$. For distinct $b,c,d$, take $x_i=(G_i)_{bc}$ and $y_i=(G_i)_{bd}$. Expanding and using Lemma~\ref{col} gives
\[
 D_{cb}E_{db}-E_{cb}D_{db}
 =(x_1-x_0)(y_2-y_0)-(x_2-x_0)(y_1-y_0)=0.
\]
Minors involving row $b$ vanish as well. Thus if $(d_b,f_b)\ne(0,0)$, we can write
\[
 (d_b,f_b)=(s u,t u),\qquad 0\ne u\in\C^6,\quad (s,t)\in\C^2\setminus\{(0,0)\}.
\]
Assign to $b$ the direction $[s:t]$, the class of $(s,t)$ up to multiplication by a nonzero scalar. It is determined by any nonzero row of this pair of columns. If $u_c\ne0$, then $c\ne b$ and symmetry gives $(D_{bc},E_{bc})=(D_{cb},E_{cb})=u_c(s,t)$. Thus $c$ has the same direction as $b$.

By Lemma~\ref{prod},
\[
\begin{array}{c|cc}
 i&G_iD&G_iE\\ \hline
 0&-G_0^2&-G_0^2\\
 1&G_1^2&0\\
 2&0&G_2^2
\end{array}
\]
Each $G_i$ has trace six, so $G_i^2\ne0$. Indeed a square-zero map sends the whole space into its kernel and kills its kernel, hence has trace zero in a basis extending a basis of the kernel. Choose for each $i$ an index $b$ with $G_i^2 e_b\ne0$. The pair $(G_i d_b,G_i f_b)$ is nonzero and retains the direction of $(d_b,f_b)$, since it equals $(sG_i u,tG_i u)$. The three rows of the table therefore force three distinct directions $[1:1],[1:0],[0:1]$.

Each direction requires at least three indices. Indeed, take an index $b$ of that direction and a nonzero column among $d_b,f_b$. The table gives $G_2d_b=G_1f_b=0$. Neither $G_2$ nor $G_1$ kills a coordinate vector, since each diagonal entry is one. The chosen column thus has at least two nonzero coordinates. Their indices differ from $b$ and have its direction. The three directions therefore require at least nine distinct indices, whereas each Gram matrix has only six columns.
\end{proof}

\medskip
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address}\quad\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}
\end{document}